\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,needspace}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={The split corner of extremizing symmetric decagons},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\PaperTitle{The split corner of extremizing symmetric decagons}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{7 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let $V$ be the vertex index and $W$ its restriction to origin-centered
enclosing quadrilaterals. Let $\delta$ be the untranslated linear
Banach--Mazur distance excess from the affine-regular hexagon. For
origin-symmetric decagons with $(W-V)/\delta^2\to1/4$ as $\delta\to0$,
two vertices merge at a corner of the limiting hexagon. We show,
conditional on the stated hexagon results and local comparisons, that
the two vertices are separated on the scale $\delta$. In anchored
coordinates the possible subsequential limits of the split vector divided by $\delta$
are exactly $g(1,2+\sqrt2)$ for $1\le g\le\sqrt2$. The possible limits of the
shortest actual edge measured in the body's gauge and divided by $\delta$
are therefore $[2+\sqrt2,2+2\sqrt2]$. The proof uses two nearly exposed
body points to control both vertices. A family of decagons realizes the
entire interval, with a separate comparison to establish the global
centered minimum.
\end{abstract}
\PaperAssuranceStatus{The split classification is provisional and
conditional on the earlier results identified below. A written argument,
adversarial AI component and manuscript reviews and selected calculations
support it.
The calculations cover specified algebra and finite configurations. The
continuous proof and its imported premises still require qualified human
or appropriate mechanical examination before the result can be treated as
established. No qualified human mathematical examination or formal proof
verification is documented.}
\section{The result and its premises}

The vertex index introduced by Bezdek and Litvak~\cite{BL} measures the
cost of enclosing a convex body by a polygon. We consider planar convex
bodies $K=-K$ with interior. Write $N_K$ for the gauge of $K$, and for
an enclosing polygon $P$ set
\[
 c_K(P)=\sum_{p\in\operatorname{vert}P}N_K(p),\qquad
 V(K)=\inf_{P\supset K}c_K(P),\qquad
 W(K)=\inf_{\substack{P\supset K,\ P=-P\\
                     \#\operatorname{vert}P=4}}c_K(P).
\]
The vertices here are the actual extreme points. Let
\[
 H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm(1,1)\},\qquad
 N_H(x,y)=\max\{|x|,|y|,|x-y|\}.
\]
Use untranslated linear Banach--Mazur distance and put
\[
 \delta(K)=\inf\{\lambda-1:\ H\subset AK\subset\lambda H,\
          A\in\mathrm{GL}_2(\mathbb R),\ \lambda\ge1\}.
\]
The quantities $V,W,\delta$ are invariant under invertible linear
maps. Set $\rho=\sqrt2$, $T=1+\rho$, $B=T/2$, $G_0=1+T$,
$\tau=\rho-1$, $s_0=2-\rho=\rho/T$ and $C_*=3+2\rho$.

The earlier sharp bound for polygons with at most ten vertices
is $1/4$ for the limiting quotient $(W-V)/\delta^2$ near $H$
\cite[Propositions 6.2 and 7.7]{Decagon}. We study the shape of the
corner split along sequences attaining this coefficient.
Saturation of the sharp bound provides a supporting line and two nearby
body points with very small deficits for that line. Their separation
forces both split vertices to stay at scale $\delta$. A distinct exact
side of the centered comparison quadrilateral then identifies one vertex
with the anchor. For the converse, we vary the split in the original
decagon and check that the other two centered orientations remain more
expensive.

We use the following hexagon premises, in the form specified in
\cite[\S2]{Decagon}.
\begin{description}
\item[H1.] $V(H)=W(H)=C_*$, and every genuine pentagon enclosing $H$
costs at least $6$~\cite[Theorem 1.1 and \S5]{Hexagon}. The vertex-index
value at $H$ is the one proved in that reference, which addresses the
affine-regular hexagon equality assertion in~\cite{BL}.
\item[H2.] The complete minimizing quadrilaterals of $H$ are the family
\[
 \left(\left(\frac{T}{T-1},\frac{S}{T-1}\right),(0,Q),
       \left(-\frac{T}{T-1},-\frac{Q}{T-1}\right),(0,-S)\right),
 \quad Q,S\ge1,\quad Q+S=T,
\]
with cyclic labels and the three images under $R^j$, $j=0,1,2$,
where $R(x,y)=(x-y,x)$~\cite[Lemma 3.1 and its final symmetry argument]{Equality}.
In particular the centered members give three orientations with $Q=S=B$.
\end{description}
The upper argument uses the local contact interface and upper comparison
of~\cite[Lemma 3.1 and \S\S4--6]{Decagon}. Section~\ref{sec:realization}
specifies the imported branch and scalar comparisons used for realization.

\begin{theorem}\label{thm:split}
Assume H1 and H2 and the cited local results. Suppose $K_n=-K_n$ are
planar polygons with at most ten vertices, $0<\delta(K_n)\to0$, and
\[
 \frac{W(K_n)-V(K_n)}{\delta(K_n)^2}\longrightarrow\frac14.
\]
Every subsequence admits a further subsequence in the anchored coordinates
of~\cite[Lemma 3.1]{Decagon}, with the reflection and relabeling described
there, in which the bodies are genuine decagons and exactly two vertices tend
to $a_0=-e_1$. Apart from this split pair and its opposite, one vertex
tends to each of $\pm e_2,\pm(1,1)$ and one opposite pair tends to the
open edges $\pm(a_0,e_2)$. The two split vertices lie at
distance $O(\delta(K_n))$ from $a_0$. After further extraction their
displacements from $a_0$, divided by $\delta(K_n)$, converge to
\[
 \{0,\ g(1,G_0)\},\qquad 1\le g\le\rho.
\]
The zero-displacement vertex is eventually $a_0$ itself. Each value of
$g$ occurs along a sequence of genuine decagons. The set of attainable
limits across such sequences of the invariant statistic
\[
 I(K)=\min_{[v,w]\ \mathrm{an\ actual\ edge}}
                  \frac{N_K(w-v)}{\delta(K)}
\]
is $[G_0,\rho G_0]=[2+\sqrt2,2+2\sqrt2]$.
\end{theorem}

\section{Equality in the upper comparison}\label{sec:equality}

Work on an arbitrary subsequence of Theorem~\ref{thm:split}. Choose
sandwich parameters $h/\delta(K)\to1$ using the defining infimum.
The anchored coordinates in~\cite[Lemma 3.1]{Decagon} give
\[
 H\subset A_hK\subset(1+h)H,\qquad
 A_h=I+hX_h,\qquad
 X_h=\begin{pmatrix}\alpha_h&\beta_h\\\gamma_h&\omega_h\end{pmatrix},
\]
with $X_h$ bounded. The fixed hexagon symmetry in the source comes
before its near-identity contact-anchor map. The points $a_0=-e_1$ and
$d_0=e_2$ belong to $K$.

Here is the local data from \cite[Lemma 3.1(2)--(5)]{Decagon}. Let $q,s$
be the two radial vertices of the actual unrestricted minimizer. Define
\[
 \begin{gathered}
 Q_h=N_K(q)\ge1,\qquad S_h=N_K(s)\ge1,\qquad
 z_h=Q_h+S_h,\quad b=z_h/2,\\
 M_h=\max\{Q_h,S_h\},\qquad t_h=M_h/z_h,\qquad
 q=-Q_h x_h,\quad s=S_h y_h,\quad x_h,y_h\in\partial K,\\
 \bar v=(Q_hx_h+S_hy_h)/z_h=(1-ha_{1,h},1-ha_{2,h}),\qquad
 u_h=a_{2,h}-a_{1,h}.
 \end{gathered}
\]
The reflection $(x,y)\mapsto(-y,-x)$ and relabeling in the source let us
take $u_h\ge0$. The centered full-body enclosure $P_c$ has a side through
$a_0$ and $q_c=-b\bar v$, with $\bar v\to c_0=(1,1)$. If $p_c$ is its
other endpoint on that side, the source supplies a form
\[
 n_h=(-1,1)+h(E_h,-F_h)\in K^\circ,\qquad
 E_h,F_h\ge0,\qquad n_h\cdot p_c=N_K(p_c),\qquad \sigma_h=E_h-F_h .
\]
Here $K^\circ$ denotes the polar $\{n:n\cdot v\le1\text{ for every }v\in K\}$.
The offsets in these displays are bounded. The radial estimate is
$z_h-T=O(\sqrt h)$, so $b\to B$.

The source also supplies a possibly different supporting inequality
$\ell_h\le1$ on $K$, with
\begin{equation}\label{eq:short}
 \ell_h=(-1+O(h^2),\,1-1/M_h+O(h)),\qquad
 0\le1-\ell_h(a_0)=O(h^2).
\end{equation}
The short side comes from the actual unrestricted minimizer or its
negative. Its containment and second-order residual are given in the
proof of~\cite[Lemma 6.1]{Sharp} and carried into the local data above.
The deficit estimate uses that actual side.

Fix the number of opposite vertex pairs and label the actual vertices.
On extraction their limiting hull is $H$, so each corner has a vertex
limit. If exactly one labelled vertex tends to $a_0$, then $(W-V)/h^2$
has limsup at most $1/(16\rho)$ along the extracted subsequence by
\cite[Lemma 4.1]{Decagon}. In the remaining case without an open-edge
vertex limit, the corresponding bound is $1/(4\rho)$ by
\cite[Lemma 4.2]{Decagon}. Both bounds transfer from $h^2$ to $\delta^2$
because $h/\delta(K)\to1$, and both are below $1/4$. Thus two or more
vertices tend to $a_0$ and at least one tends to the open edge
$(a_0,d_0)$. The two pairs at $\pm a_0$, one at each of $\pm d_0,\pm c_0$,
and one pair on the open edges already consume all five opposite pairs.
In particular $a_0$ has exactly two vertices tending to it. Counting
concerns actual vertices at every scale.

Extract limits of the bounded coefficients, denoting the limits by
unsuffixed symbols. Since $z_h/2\le M_h\le z_h-1$ and $z_h\to T$, we have
$M\in[B,\rho]$ and $t=M/T$, as in \cite[(4.1)]{Decagon}. Put
$\lambda=(2M-T)/\tau$ and $v_*=\lambda u$. The hypothesis and
$h/\delta(K)\to1$ give limiting quotient $1/4$ with denominator $h^2$.
The first inequality below is \cite[(4.2)]{Decagon}. The second is the
envelope in the proof of \cite[Proposition 6.2]{Decagon}.
\[
 \frac14\ \le\ \frac{v_*(s_0\lambda\sigma-v_*)}{4\rho}
 \ \le\ \frac{v_*[\min\{T,s_0v_*+3-\rho\}-v_*]}{4\rho}.
\]
The envelope has a strict maximum $1/4$ at $v_*=\rho$. Equality then
gives $s_0\lambda\sigma=T$. To see what this forces on the radial
gauges, use the fact that the count leaves a unique vertex tending to
$c_0$. Then \cite[Lemma 6.1]{Decagon} gives $\sigma\le u+1+1/t$.
Multiplication by $\lambda\ge0$ yields
$\lambda\sigma\le v_*+\beta_*(M)$ with $\beta_*(M)=\lambda(1+T/M)$.
The exact deficit is
\begin{equation}\label{eq:cap-deficit}
 1+\frac{T}{\rho}-\beta_*(M)
 =\frac{(\rho-M)(2M+T^2/\rho)}{\tau M}\ge0
 \qquad (B\le M\le\rho).
\end{equation}
This is \cite[(6.3)]{Decagon}. At equality,
$\lambda\sigma-v_*=T/s_0-\rho=1+T/\rho$. The cap therefore makes
the deficit zero. It follows that $M=\rho$, $t=s_0$, $\lambda=1$,
$u=\rho$, and $\sigma=T+1/s_0$.

For the geometric consequences retain the nonnegative terms in the
metric rows. Put $D_X=\lim(\alpha_h-\gamma_h)$ and
$J=\lim(\omega_h-\beta_h)$ and $F=\lim F_h\ge0$. Taking limits in the
short, outer and inner metric rows of \cite[(3.6)--(3.8)]{Decagon} gives
\[
 \begin{split}
 D_X&\ge-1/(M-1),\\
 t(\sigma+D_X+F)+(1-t)(J+F)&\le1,\qquad J+F\ge0 .
 \end{split}
\]
In the chain $\sigma\le1/t-D_X-F\le1/t+1/(M-1)$ the endpoints
now agree. Therefore $D_X=-T$ and $F=0$. Equality in the outer row
then gives $J=0$ as well.

Let $\theta=1-1/\rho=1/G_0$ and take the inner point
$j_h=A_h^{-1}a_0=a_0+h(\alpha_h,\gamma_h)+O(h^2)\in K$.
Evaluating \eqref{eq:short} at $j_h$ gives
$-\alpha_h+\theta\gamma_h\le o(1)$. Since
$\gamma_h-\alpha_h\to T$ and $\theta T=1-\theta$, it follows
that $\liminf\alpha_h\ge1$. The outer $x$ strip at $a_0$ gives
$\alpha_h\le1$. We obtain
\begin{equation}\label{eq:inner}
 j_h=a_0+h(1,G_0)+o(h),\qquad 1-\ell_h(j_h)=o(h).
\end{equation}
The normal in \eqref{eq:short} need only converge in its second
coordinate. No rate for $M_h\to\rho$ is required.

\section{Both vertices lie on the first-order scale}\label{sec:vertices}

\subsection{Two nearly exposed points}

The short-side limit $\ell_0=(-1,\theta)$ strictly exposes $a_0$ on
$H$. At each other vertex of $H$, the deficit for $\ell_0$ divided
by the distance to $a_0$ is positive. The minimum of these finitely
many ratios and the triangle inequality yield
$1-\ell_0(x)\ge c_0'|x-a_0|$ for all $x\in H$.
The sandwich and $A_h=I+O(h)$ give $K=H+O(h)$ in Hausdorff
distance. For $v\in K$, use
\[
 1-\ell_h(v)=1-\ell_h(a_0)+\ell_0(a_0-v)
                         +(\ell_h-\ell_0)(a_0-v).
\]
The final term is $o(1)|v-a_0|$. Comparing $v$ with a point of
$H$ at distance $O(h)$ yields constants $c>0,C<\infty$ with
\begin{equation}\label{eq:exposure}
 1-\ell_h(v)\ge c|v-a_0|-Ch .
\end{equation}

The decisive estimate bounds weighted distance even for vertices of
vanishing weight. It extends the deficit-weight and distance arguments
in \cite[Lemmas 4.1 and 5.1]{Decagon} to two representations. Suppose a split vertex escapes the $h$ scale and
extract so that its distance divided by $h$ tends to infinity.
Together with the nonsplit vertices, which have distinct limits from
$a_0$, call any vertex with this property far. After extraction all
vertices except possibly the other split vertex are far.
For any convex representation $r=\sum_i w_i v_i$ of $r=a_0$ or
$r=j_h$, \eqref{eq:exposure} and nonnegativity of every deficit give
\begin{equation}\label{eq:weighted}
 \sum_{\mathrm{far}\ i}w_i|v_i-a_0|
 \le \frac{2}{c}\sum_{\mathrm{far}\ i}w_i(1-\ell_h(v_i))
 \le \frac{2}{c}(1-\ell_h(r))=o(h).
\end{equation}
The total far weight is $o(1)$ because the minimum far distance divided
by $h$ tends to infinity. Thus at least one vertex remains, and the
sole remaining vertex $v_{\rm near}$ has weight $1-o(1)$ in both
representations. For either choice of $r$,
\[
 r-a_0=w_{\rm near}(v_{\rm near}-a_0)+o(h).
\]
The representation of $a_0$ gives $v_{\rm near}-a_0=o(h)$. The
representation of $j_h$ then contradicts \eqref{eq:inner}.
This proves boundedness of the two split displacements divided by $h$.

\subsection{Limiting segment and the exact anchor}

Extract limits $b_1,b_2$ of the two scaled displacements. Every
nonsplit vertex has a fixed positive short-side gap. The total weight of these vertices is $O(h^2)$ in a representation of
$a_0$ and $o(h)$ in one of $j_h$. Dividing both displacement identities
by $h$ and passing to the limit shows that $[b_1,b_2]$ contains
$0$ and $(1,G_0)$. Also $\ell_0(b_i)\le0$ by \eqref{eq:short}.
The segment contains two distinct points on the boundary line, so its
line is that boundary line. Thus $b_i=g_i(1,G_0)$.

At a vertex $v=a_0+h b_i+o(h)$, the outer $x$ strip gives
$g_i-\alpha_h\ge-1+o(1)$, hence $g_i\ge0$. The outer $y-x$ strip
gives $Tg_i+D_X\le1$ in the limit, hence $g_i\le(1+T)/T=\rho$.
Since the segment contains the parameters $0$ and $1$, its endpoints
are $0$ and $g\in[1,\rho]$.

These limits give a vertex $a_0+o(h)$. To identify it exactly, use the
distinct side of $P_c$ through $a_0$ and $q_c=-b\bar v$. Its actual
outward form, normalized to have value $1$ on the side, is
\[
 \ell_{c,h}=(-1,\theta_c(h)),\qquad
 \theta_c(h)=\frac{b\bar v_x-1}{b\bar v_y}\longrightarrow 1-1/B .
\]
For the positive-displacement vertex $v_+$,
\[
 1-\ell_{c,h}(v_+)
   =hg\bigl[1-(1-1/B)G_0\bigr]+o(h)=hg\tau+o(h)>0 .
\]
Every nonsplit vertex has fixed positive limiting slack for this form.
Since $a_0\in K$ lies on the exact side, any convex representation of
it uses only vertices on that side. The sole remaining vertex is
therefore $a_0$ itself. Figure~\ref{fig:split} shows how the two
supporting directions differ.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=2.55cm,y=.58cm,>=Stealth,font=\small]
\draw[->] (-.10,0)--(1.92,0) node[right] {$\xi$};
\draw[->] (0,-.28)--(0,6.12) node[above] {$\psi$};
\draw[dashed,gray] (0,3.4142)--(1.80,5.2142)
  node[right,black] {$\psi-\xi=G_0$};
\draw[densely dashed,orange!80!black] (0,0)--(1.0,5.8284)
  node[above left,black] {centered side};
\draw[blue!65!black] (0,0)--(1.67,5.7018)
  node[above right,black] {short side};
\draw[blue!65!black,very thick] (1,3.4142)--(1.4142,4.8284);
\fill (0,0) circle (1.6pt) node[below left] {$0$};
\fill (1,3.4142) circle (1.6pt) node[below right] {$(1,G_0)$};
\fill (1.4142,4.8284) circle (1.6pt) node[below right] {$(\rho,\rho G_0)$};
\end{tikzpicture}
\caption{Limiting displacements $(\xi,\psi)$ at $a_0$. The segment between
the marked nonzero points is the range of the second vertex. The
centered side has a larger limiting slope, so this segment has strict
slack for it.}
\label{fig:split}
\end{figure}

\subsection{Intrinsic amplitude}

In a convex polygon with the origin in its interior the cyclic vertex
order agrees with angular order. No other vertex tends to the ray of
$a_0$ in the extracted configuration. Thus $v_+$ and $a_0$ are adjacent,
and their edge and its opposite are the only shrinking edges. The
sandwich gives uniform convergence of the gauges on bounded sets.
Since $h/\delta(K)\to1$, the scaled gauge length of either short edge
tends to $N_H(g(1,G_0))=gG_0$. The other scaled gauge lengths tend to
infinity. Also $N_{LK}(Lw-Lv)=N_K(w-v)$ for every invertible $L$,
and $L$ preserves actual edges. Hence $I(K)$ is invariant under the
coordinate changes. We can identify a construction's amplitude from
$I(K)$ without identifying the chart of its actual unrestricted
minimizer. Every subsequence has the extraction just used. This proves
necessity and reduces realization to attaining each value of $I(K)$.

\section{Realization of every split amplitude}
\label{sec:realization}

We prove the realization assertion in Theorem~\ref{thm:split} by moving
the split vertex along the short side of the witness
in~\cite[Section~7]{Decagon}. This keeps both enclosing branches feasible
and preserves their actual costs. To compare with \(W\), we first bound
every centered enclosure in the main orientation and then exclude the
other two limiting centered orientations. The latter step uses the
changed short-corner data.

\subsection{The varied decagons and their enclosing branches}

Fix \(g\in[1,\rho]\). Choose \(\eta>0\) sufficiently small and hold it
fixed while \(e\downarrow0\). Set
\[
 \begin{gathered}
 s=s_0+\eta,\qquad m=T+1/s-\eta,\qquad A=1-e,\qquad D=1-Te,\\
 d=G_0g,\qquad \ell=d-g=Tg,\\
 v=(A,D),\qquad z_e=(-s,1-s+sme),\qquad w=(-1+ge,de),\\
 K=K^g_{e,\eta}=\operatorname{conv}\{\pm e_1,\pm v,\pm e_2,\pm z_e,\pm w\}.
 \end{gathered}
\]
Here \(0<s<1\) and \(m>G_0=T\rho\) for sufficiently small \(\eta\).
Constants and thresholds in \(e\) below may depend on the fixed parameters
\(g,\eta\).

\begin{lemma}\label{lem:split-witness-geometry}
For all sufficiently small \(e>0\), the body \(K^g_{e,\eta}\) is a genuine
decagon, and
\[
 0<\delta(K^g_{e,\eta})\le e+G_0e^2.
\]
Its gauge is the maximum of the absolute values of the forms
\[
 n_0=(1,e/D),\qquad n_1=(Te/A,1),\qquad n_u=(-1+me,1),
 \qquad n_4=(-1,1/G_0),
\]
and
\begin{equation}\label{eq:split-witness-long-facet}
 n_l=
 \frac{\bigl(-(1-s)+(d-sm)e,\ (1-s)-ge\bigr)}
 {(1-s)+[s(m-\ell)-g]e-gsme^2}
 =(-1+\ell e,1-\chi e)+O(e^2),
 \qquad \chi=\frac{s(m-\ell)}{1-s}>0.
\end{equation}
\end{lemma}

\begin{proof}
The rays have the cyclic half-order \(e_1,v,e_2,z_e,w,-e_1\), followed
by their negatives. The consecutive ray determinants are positive for
small \(e\), including \(\det(w,-e_1)=de\). Edges between consecutive
rays lie in their respective angular sectors, so the polygon in this
order is simple. The consecutive turns at \(v,e_2,z_e,w,-e_1\) are
\[
 \begin{gathered}
 1-G_0e,\qquad s[1+(\rho-m)e+me^2],\\
 se(m-\ell-mge),\qquad (1-s)\ell e-gsme^2,\qquad ge(1+e).
 \end{gathered}
\]
Each is positive for small \(e\), since \(m>G_0\ge\ell\).
Thus all ten points are extreme. The forms \(n_0,n_1,n_u,n_l,n_4\)
equal one on the successive edges in the displayed half-order.
Solving the two equations at \(z_e,w\) gives
\eqref{eq:split-witness-long-facet}, with denominator tending to \(1-s\).

Use the map
\[
 M_e=\begin{pmatrix}1+e&0\\G_0e&1\end{pmatrix}.
\]
Its inverse fixes \(e_2\) and takes \((1,1)\) to
\((e e_1+v)/(1+e)\in[e_1,v]\). With \(a_0=-e_1\), it takes \(a_0\) to
\[
 a_0+\frac{w-a_0}{g(1+e)}\in[a_0,w].
\]
The fraction is strictly between zero and one even at \(g=1\).
These incidences give \(H\subset M_eK\) by symmetry. For the outer
inclusion use \(N_H(x,y)=\max\{|x|,|y|,|x-y|\}\).
At \(M_ee_1,M_ev,M_ee_2,M_ez_e\) its values are respectively
\(1+e,\ 1+e-G_0e^2,\ 1,\ 1+(1-s\eta)e\) for small \(e\).
At \(M_ew\) the diagonal strip has value
\[
 1+T(g-1)e+Tge^2\le 1+e+G_0e^2,
\]
and the absolute \(x\) and \(y\) strips are bounded by \(1+e\)
and \(O(e)\), respectively. Thus \(M_eK\subset(1+e+G_0e^2)H\).
A zero distance excess would give an invertible linear map onto \(H\)
by taking a convergent subsequence of bounded sandwich maps with bounded
inverses. Such a map would preserve the number of extreme vertices.
\end{proof}

For \(Z=Q+S\), the branch construction of
\cite[Section~7.2, Lemma~7.3]{Decagon} uses
\begin{equation}\label{eq:split-witness-stars}
 \begin{split}
 p_e(Q,S)
  &=\frac{\bigl(AS[(A-D)Q-1],\ DQ[1+(A-D)S]\bigr)}{AQ+DS-1},\\
 P_e(Q,S)&=(p_e(Q,S),-Qv,-p_e(S,Q),Sv),\\
 F_e(Q,S)&=Z+n_u\cdot p_e(Q,S)+n_u\cdot p_e(S,Q).
 \end{split}
\end{equation}
The centered branch has \(Q=S=Z/2\), and the other has
\(Q=1+\eta,\ S=Z-1-\eta\). For fixed small positive \(\eta\), that
lemma gives a closed interval \(I_\eta\) about \(T\) on which both
branches enclose the body at \(g=\rho\) for all sufficiently small
\(e\). Since \(w-a_0\) is \(g/\rho\) times the split vector at
\(g=\rho\), the body at \(g\le\rho\) is contained in that body.
Consequently both branches enclose every \(K^g_{e,\eta}\) on the same
interval.

Their actual costs remain \(F_e\). The radial gauges are \(Q,S\) since
\(v\) is an actual vertex. At \(p_e(Q,S)\), the limiting star is
\((-S,Q)/(Z-1)\). Of the competing signed forms, only \(n_l\) tends
to the same form as \(n_u\). The coordinate forms are strictly below
the selected value \(Z/(Z-1)\), and the limiting \(n_4\) value is
\((S+Q/G_0)/(Z-1)<Z/(Z-1)\). By
\eqref{eq:split-witness-long-facet},
\[
 (n_u-n_l)\cdot p_e(Q,S)
 =e\,\frac{(m-\ell)(sZ-S)}{(1-s)(Z-1)}+O(e^2).
\]
For the other star, the corresponding numerator uses \(sZ-Q\).
At \(Z=T\) the larger radial fraction is \(1/2\) on the centered
branch and \((\rho-\eta)/T\) on the other. Both are smaller than
\(s=s_0+\eta\), since \(s_0=\rho/T\). Shrinking \(I_\eta\) retains
these strict inequalities throughout it. Thus \(n_u\) selects the
actual gauge at both stars in \eqref{eq:split-witness-stars}, with
negation at the opposite star. The limiting cost \(G(Z)=Z+2Z/(Z-1)\) has
\(G''(Z)=4/(Z-1)^3>0\) on this interval, which lies in \(Z>1\).

\subsection{The actual centered minimum}

\begin{proposition}\label{prop:split-witness-centered}
Under \textup{(H1)--(H2)}, for every fixed \(g\in[1,\rho]\) and
sufficiently small fixed positive \(\eta\), all sufficiently small
\(e>0\) satisfy
\[
 W(K^g_{e,\eta})=\min_{Z\in I_\eta} F_e(Z/2,Z/2).
\]
\end{proposition}

\begin{proof}
We first consider centered enclosures \(p,q,-p,-q\) near the main
limiting orientation, where \(q\to -B(1,1)\). The following reset
uses the same anchors and valid forms as
\cite[Section~7.3, Lemma~7.4]{Decagon}. Put
\[
 L_e=\frac{(1,1)}{A+D},\qquad Q=-L_e\cdot q,\qquad
 \xi=(n_0-n_1)\cdot q .
\]
The form \(L_e\) is a convex combination of \(n_0,n_1\) with both
weights tending to \(1/2\). Hence \(N_K(q)\ge Q+c|\xi|\) for a
fixed \(c>0\), and the point at \(\xi=0\) is \(q=-Qv\).
The two necessary side inequalities from \(a_0,e_2\) have rows and
right-hand sides
\[
 U(q)=\begin{pmatrix}q_y&-q_x-1\\1+q_y&-q_x\end{pmatrix},
 \qquad c(q)=\binom{-q_y}{-q_x},\qquad U(q)p\ge c(q).
\]
At \(e=\xi=0\) the two rows sum to \((2Q-1)n_u\).
Thus \(n_u\) has positive dual weights on a small collar, and
\(N_K(p)\ge n_u\cdot\pi(q)\), where \(\pi(q)\) is the solution of the
two equalities. Let \(\Sigma_e(Q,\xi)=2n_u\cdot\pi(q)\).
At \(e=\xi=0\) the transverse direction is proportional to \((1,-1)\).
In this direction the two row derivatives are both \((-1,-1)\),
which annihilate the limiting star \((-Q,Q)/(2Q-1)\), and the
right-hand-side derivatives sum to zero. It follows that
\(\partial_\xi\Sigma_0(Q,0)=0\) for every nearby \(Q\).
Choose a fixed outer collar and then a threshold in \(e\) so that
\(|\partial_\xi\Sigma_e|\le c\) there. Choose the inner collar
afterward so that its segments to \(\xi=0\) stay in the outer collar
and \(2Q\in I_\eta\). The full cost in the inner collar is bounded below
by
\[
 2Q+2c|\xi|+\Sigma_e(Q,\xi)
 \ \ge\ F_e(Q,Q)+c|\xi|.
\]
This bound uses the relaxed intersection only as a lower estimate.
The actual centered branch in \eqref{eq:split-witness-stars} supplies
the matching upper estimate.

For the other two orientations introduce the smaller body
\[
 K^0=\operatorname{conv}\{\pm e_1,\pm v,\pm e_2,\pm w\},
 \qquad C=1-ge,\qquad n_2=(-(1-de)/C,1).
\]
Its four edge forms are \(n_0,n_1,n_2,n_4\), taken with both signs.
Indeed, deleting \(z_e\) replaces its two incident facets by the edge
\([e_2,w]\). The turns there at \(e_2,w\) are
\(A(1-de)+TeC\) and \((d-g)e\), which are positive for small \(e\).
The other turns are unchanged. The calculations below use the necessary
side inequalities
from \cite[Section~7.3, Lemma~7.5]{Decagon}, with the new \(g,d\)
in those rows.

\paragraph{Orientation \(0\).}
Near \(q=Be_2\) the active old forms are \(n_1,n_2\), since all the
other signed forms have strict limiting gaps. Put
\[
 Q=\tfrac12(n_1+n_2)\cdot q,\qquad \xi=(n_1-n_2)\cdot q.
\]
Then \(N_{K^0}(q)=Q+|\xi|/2\), with reset \(q=Qe_2\) at \(\xi=0\).
The necessary contacts \(v,-w\) give
\[
 \begin{pmatrix}q_y-D&A-q_x\\q_y-de&-C-q_x\end{pmatrix}p
 \ge \binom{Aq_y-Dq_x}{Cq_y+deq_x}.
\]
At \(e=\xi=0\) both dual weights for the selected form \(n_0\) are
\(1/(2Q-1)>0\). Let \(\pi^0\) be the equality solution and
\(\Sigma_e^0=2n_0\cdot\pi^0\). At \(e=0\) one has
\(q=(\xi,Q+\xi/2)\). The transverse derivatives of both rows are
\((1/2,-1)\), which annihilate the limiting star
\((2Q,Q)/(2Q-1)\), and the two right-hand-side derivatives are
\(-1/2,1/2\). Thus \(\partial_\xi\Sigma_0^0(Q,0)=0\).
Choose the outer collar and small-\(e\) threshold to keep the dual
weights positive and \(|\partial_\xi\Sigma_e^0|\le1/2\).
An inner collar then keeps the reset segments inside the outer one.
The lower objective, using the old radial gauge, satisfies
\[
 2Q+|\xi|+\Sigma_e^0(Q,\xi)
 \ \ge\ 2Q+\Sigma_e^0(Q,0)+|\xi|/2.
\]
At the reset, with \(Z=2Q\), the equality solution is
\[
 (\pi^0)_x=\frac{ACZ}{A(Q-de)-C(D-Q)},\qquad
 (\pi^0)_y=Q+(D-Q)(\pi^0)_x/A.
\]
The denominator has linear coefficient \(T+g-d-(1+g)Q\) in \(e\),
and \((\pi^0)_y\) tends to \(Q/(Z-1)\). Substitution gives
\begin{equation}\label{eq:split-witness-orientation0}
 2Q+\Sigma_e^0(Q,0)
 =G(Z)+e\,\frac{Z[1-2T+2d-gZ]}{(Z-1)^2}+O(e^2).
\end{equation}

\paragraph{Orientation \(1\).}
Near \(q=-Be_1\) use the same \(\theta=1/G_0=g/d\) and
\(q=(-Q+\theta y,y)\). The active old forms \(-n_0,n_2,n_4\)
give the exact radial excess
\[
 N_{K^0}(q)-Q
 =\max\{0,-a^-_e y,a^+_e(y-dQe)\},\qquad
 a^-_e=\theta+e/D,\quad a^+_e=(1-\theta)/C.
\]
The contacts \(e_2,v\) give
\[
 \begin{pmatrix}y-1&-q_x\\y+D&-A-q_x\end{pmatrix}p
 \ge \binom{-q_x}{Ay-Dq_x}.
\]
At \(e=y=0\) both dual weights for \(n_1\) are \(1/(2Q-1)>0\).
If \(\pi^1\) is the equality solution and \(\Sigma_e^1=2n_1\cdot\pi^1\),
the full lower objective using the old radial gauge is
\begin{equation}\label{eq:split-witness-full-clamp}
 \mathcal J_e(Q,y)
 =2Q+2\max\{0,-a^-_e y,a^+_e(y-dQe)\}+\Sigma_e^1(Q,y).
\end{equation}
Summing the two rows at \(e=0\) and differentiating at \(y=0\)
gives
\[
 \partial_y\Sigma_0^1(Q,0)=\frac{2(2\theta-1)}{(2Q-1)^2}.
\]
At \(Q=B\) the limiting exterior slopes of
\eqref{eq:split-witness-full-clamp} are \(-1\) and \(1\).
Choose an outer collar and small-\(e\) threshold so that dual weights
stay positive and the exterior slopes are respectively at most
\(-1/2\) and at least \(1/2\). The lower objective can then be clamped
to \(0\le y\le dQe\) on an inner collar whose clamping segments stay
inside the outer one. Integration gives an excess of at least
\(|y|/2\) on the left and \((y-dQe)/2\) on the right. In particular
this step does not require a prior rate of transverse convergence.

On the clamped interval put \(y=de\upsilon\), \(0\le\upsilon\le Q\).
The limiting equality solution is \((Q,Z)/(Z-1)\).
The sum of the two rows has linear coefficient
\((2d\upsilon-T,1-2g\upsilon)\), and the sum of their right-hand
sides has coefficient \((d-2g)\upsilon-TQ\).
Using \(n_1=(Te/A,1)\) therefore gives
\[
 \mathcal J_e(Q,de\upsilon)
 =G(Z)+e\,\frac{Z(T-2)+2(2g-d)\upsilon}{(Z-1)^2}+O(e^2).
\]
The remainders are uniform for bounded \(Q,\upsilon\) on the collar
because the denominators stay separated from zero.
Since \(2g-d=-\rho g<0\), the least first coefficient is at
\(\upsilon=Q\). This gives the radial lower function
\begin{equation}\label{eq:split-witness-orientation1}
 G(Z)+e\,\frac{Z[T-2-\rho g]}{(Z-1)^2}-O(e^2).
\end{equation}

\paragraph{Transfer to \(K\) and orientation exclusion.}
Both star bounds use actual forms \(n_0,n_1\) of \(K\) and necessary
contacts of \(K\). To transfer the radial bounds, note that
\[
 n_2-n_u=((\ell-m)e+O(e^2),0),\qquad
 n_2-n_l=(O(e^2),\chi e+O(e^2)).
\]
In orientation \(0\), replacing \(n_2\) by \(n_u\) in the radial
maximum loses at most \(O(e|q_x|+e^2)=o(e)\) along a localizing
sequence. In orientation \(1\), replacing \(n_2\) by \(n_l\) loses
at most \(O(e|q_y|+e^2)=o(e)\). The other old forms in these
radial maxima remain valid. This transfers the lower bounds without
comparing the two bodies' infima by inclusion.

For either radial function \(G(Z)+e\varphi(Z)\) in
\eqref{eq:split-witness-orientation0} and
\eqref{eq:split-witness-orientation1}, \(\varphi\) is Lipschitz
on the fixed radial collar. Since
\[
 G(Z)-C_*=\frac{(Z-T)^2}{Z-1},
\]
the sum of this nonnegative radial excess and
\(e[\varphi(Z)-\varphi(T)]\) is bounded below by \(-O(e^2)\)
by completing the square. Thus every localizing sequence in the
two competing orientations has cost at least \(C_*+\kappa_j e+o(e)\),
where
\[
 \kappa_0=B[1-2T+(2G_0-T)g],\qquad
 \kappa_1=B[T-2-\rho g].
\]
The main centered branch at \(Z=T\) has coefficient
\(\kappa_2=B(1+T-\rho m)\) by the common scalar expansion in
\cite[Section~7.4]{Decagon}. At \(\eta=0\) it equals \(-BT\), and
\[
 \kappa_0-\kappa_2=3B+B(2G_0-T)(g-1),\qquad
 \kappa_1-\kappa_2=1+B\rho(\rho-g).
\]
Both differences are positive on the entire closed amplitude interval.
They stay positive for sufficiently small fixed positive \(\eta\).

Centered minimizers exist because a cost bound bounds their vertices
and any limiting centered hull that contains \(K\) is full dimensional.
Its two opposite vertex pairs therefore remain distinct and extreme.
As \(K\to H\), the feasible main branch gives an upper cost tending
to \(C_*\), and a subsequential limit of the minimizing hulls contains
\(H\). Uniform gauge convergence on bounded sets and \textup{(H1)}
then give a matching lower limit. Every limiting hull is a centered
minimum at \(H\), so \textup{(H2)} leaves
exactly the three limiting orientations
\cite[Lemma~3.1]{Equality}. A sequence of minimizers outside the inner
main collar would have a subsequence at one of the competing limits.
Its strict first-order cost gap contradicts the feasible main branch.
Hence the reset lower bound and the feasible centered branch give the
asserted global minimum.
\end{proof}

\subsection{The extremizing sequence and its intrinsic amplitude}

Write \(\Phi_{c,e}(Z)=F_e(Z/2,Z/2)\) and
\(\Phi_{a,e}(Z)=F_e(1+\eta,Z-1-\eta)\) on \(I_\eta\).
The kernel and its arguments are exactly those of
\cite[Section~7.4]{Decagon}. For both branches the leading functions
are
\[
 \Phi_{j,e}(Z)=G(Z)+e f_1(Z)+e^2 f_{2,j}(Z)+O(e^3),\qquad
 f_1(Z)=\frac{Z[G_0-m(Z-1)]}{(Z-1)^2}.
\]
The kernel is rational with denominator separated from zero on
the fixed collar, so this expansion holds also for its first two
derivatives in \(Z\). The derivatives of both costs have opposite
signs at the interval endpoints and the second derivatives are
positive throughout it for small \(e\). Their minima are interior,
and stationarity with \(G'(T)=0\), \(G''(T)=\rho\) gives the common
first displacement \(-e f_1'(T)/\rho+O(e^2)\). The resulting common
radial correction \(-f_1'(T)^2/(2\rho)\) cancels at order \(e^2\).
At fixed \(Z\),
the coefficient of \(e^2\) in the derivative of the kernel with
respect to \(\Pi=QS\) is
\[
 \frac{2\rho Z[m(Z-1)-\rho Z]}{(Z-1)^3}.
\]
Evaluating at \(T\) and multiplying by the difference
\((\tau-2\eta)^2/4\) between the two products yields
\[
 \min\Phi_{c,e}-\min\Phi_{a,e}=c_\eta e^2+O(e^3),\qquad
 c_\eta=\frac{(\tau-2\eta)^2T(m-T)}{2\rho}
 \longrightarrow\frac14\quad(\eta\downarrow0).
\]
Proposition~\ref{prop:split-witness-centered} identifies the centered
minimum with \(W\), and feasibility gives \(V\le\min\Phi_{a,e}\).
Hence \(W-V\ge c_\eta e^2-O(e^3)\) at each fixed positive \(\eta\).

For the fixed \(g\), take \(\eta_n\downarrow0\). At each fixed
\(\eta_n\) choose \(e_n\downarrow0\) below the geometry, collar and
comparison thresholds and small enough that the scaled remainder
tends to zero. For the resulting decagons write
\(\Delta_n=W(K_n)-V(K_n)\) and \(\delta_n=\delta(K_n)>0\).
We have
\[
 \frac{\Delta_n}{e_n^2}\ge\frac14-o(1),\qquad
 \frac{\delta_n}{e_n}\le1+G_0e_n .
\]
The asymptotic upper bound of \cite[Proposition~6.2]{Decagon} gives
\(\Delta_n/\delta_n^2\le 1/4+o(1)\). Using the two preceding
inequalities in the respective directions gives
\[
 \frac{\Delta_n}{\delta_n^2}
 \ge\frac{1/4-o(1)}{(1+G_0e_n)^2},
 \qquad
 \left(\frac{\delta_n}{e_n}\right)^2
 \ge\frac{1/4-o(1)}{1/4+o(1)}.
\]
Thus the gap quotient tends to \(1/4\) and \(\delta_n/e_n\to1\).

The two opposite short edges have vector \(e_n g(1,G_0)\) up to
sign, and every other edge has a nonzero limiting vector.
Gauge convergence gives
\[
 \min_{[u,v]\ \mathrm{edge\ of}\ K_n}
 \frac{N_{K_n}(v-u)}{\delta_n}\ \longrightarrow\ gG_0 .
\]
This quantity is invariant under invertible linear maps. The
necessity assertion of Theorem~\ref{thm:split} therefore identifies
the amplitude in an extracted anchored chart as \(g\). The same
construction works at both \(g=1\) and \(g=\rho\), so it realizes the
whole closed interval.

\section{Scope, further extensions, and assurance}

Theorem~\ref{thm:split} concerns the two split vertices at the leading
Banach--Mazur scale, along sequences approaching the decagon coefficient
$1/4$. It classifies attainable limits across sequences. Interleaving two realizing
sequences gives an extremizing sequence with two subsequential amplitudes. A classification of the
remaining vertex displacements, an effective neighborhood, and an
exact formula for the unrestricted cost of the witnesses would require
further arguments.

\paragraph{Research standard, status and verification.}
The author uses the AI Assisted Mathematical Research Public Release
Standard (AIM-R), his own published research and verification protocol,
version~2.6, editorial edition~2~\cite{Standard}, with its organization
and readability companion~\cite{Readability}. The split theorem is a
provisional candidate with the dependencies in Sections~1, \ref{sec:equality}
and \ref{sec:realization}. The written arguments handle all subsequences
and the global centered comparison. Python and SymPy reproduce the
changed local algebra. The component reviewer also supplied independent
symbolic checks and finite exact tests in $\mathbb{Q}(\sqrt2)$.
The verification report identifies which steps those computations
exercise and which steps rely on the analytic proof.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with discovery, calculation,
checking and manuscript preparation. ChatGPT (OpenAI) performed
adversarial AI component review of the precursor proof. Its report
reconstructs the weighted-distance estimate, exact anchor, competing
orientations and diagonal limit within the stated conditional scope.
Claude (Anthropic) provided adversarial AI review of the complete
Revision~1 manuscript and a separate article-first exposition assessment.
A briefed follow-up by the same model confirmed the expanded
Section~2 explanations and their alignment with the cited sources.
Robert Barritz selected the target, directed the investigation and
retains responsibility for release and corrections. No qualified human
mathematical examination or formal proof verification is documented.

\paragraph{Supporting material.}
Version~1 is accompanied by
\begin{quote}\footnotesize
\nolinkurl{PLANAR_DECAGON_SPLIT_PROFILE_SUPPORT_V1_20261107.zip}.
\end{quote}
It supplies the article, exact source passages, reviewed precursor,
and the report
\begin{quote}\footnotesize
\nolinkurl{report/PLANAR_DECAGON_SPLIT_PROFILE_VERIFICATION_REPORT_V1_20261107.pdf}.
\end{quote}
From the extracted support root, \verb|python -B verify_support.py --math|
replays the local algebra with bundled Python wheels. The support
README separates file identity, mathematical replay and source
rebuilding. The review report and returned code record their own scope.

\paragraph{Reuse and corrections.}
Original material is offered under CC0~1.0 Universal.
Included software and cited materials retain their applicable rights.
Corrections can be reported at \url{https://tally.so/r/XxVr7O},
identifying the edition and affected statement.

\Needspace{14\baselineskip}

\end{document}